\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={A sharp uncertainty principle for Möbius inversion},
 pdfsubject={Simultaneous sparsity of arithmetic functions and their divisor sums}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\D}{\mathcal D}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\De}{\Delta_\nu}
\newcommand{\Sf}{\mathcal S_\nu}
\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries A sharp uncertainty principle for M\"obius inversion\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Pollack and Sanna asked for which \(\delta>0\) a nonzero arithmetic
function and its M\"obius transform can each have \(O(x/(\log x)^\delta)\)
nonzero values up to \(x\). They showed that \(\delta=1/2\) is possible.
We prove that \(1/2\) is optimal. If one count is \(O(x/\sqrt{\log x})\),
the other cannot be \(o(x/\sqrt{\log x})\). We also determine the sharp
leading constants. For functions nonzero at \(1\), both counts can be at
most \(Cx/\sqrt{\log x}\) for all sufficiently large \(x\) exactly when
\(C>\sqrt{6/\pi^3}\). We give the full criterion for unequal exponents
and constants. We also determine the best constant in Sanna's density
inequality for multiplicative inputs.
\end{abstract}

\section{How sparse can both supports be?}

Suppose \(g(1)=1\) and put \(f(n)=\sum_{d\mid n}g(d)\).
At a prime \(p\) we have \(f(p)=1+g(p)\), so at least one of the two
functions is nonzero. What happens at products of primes?
If \(f(2)=f(3)=0\), then \(g(2)=g(3)=-1\), so
\[
 f(6)=1-1-1+g(6)=g(6)-1.
\]
Making \(f(6)\) vanish costs another nonzero value of \(g\).
If instead \(g(2)=-1\) and \(g(3)=0\), we can make \emph{both}
functions vanish at \(6\) by taking \(g(6)=0\). How far can such
cancellations go?

Following Pollack and Sanna \cite{PS}, call two complex arithmetic functions a
\emph{M\"obius pair} if
\begin{equation}\label{pair}
 f(n)=\sum_{d\mid n}g(d),\qquad\text{or equivalently}\qquad
 g(n)=\sum_{d\mid n}\mu(n/d)f(d),
\end{equation}
where \(\mu\) is the M\"obius function. Write \(A_u(x)=\#\{n\le x:u(n)\ne0\}\).
Pollack \cite[p.~119]{P} proved that the two supports cannot both be finite
unless the pair is zero. Pollack and Sanna \cite[Theorem~1.1]{PS} showed
that for a nonzero M\"obius pair, if the reciprocals of the elements of
one support have finite sum, the other support has positive natural density.

Pollack and Sanna \cite[\S6, p.~471]{PS} asked for which \(\delta>0\)
both counts can be \(O(x/(\log x)^\delta)\) for a nonzero pair.
They gave examples for \(\delta\le1/2\). For \(\delta>1\) both
reciprocal sums would converge, contradicting their density theorem.
They left open the range \(1/2<\delta\le1\).

\begin{theorem}\label{threshold}
Let \(\alpha,\beta>0\). There is a nonzero M\"obius pair with
\begin{equation}\label{counts}
 A_f(x)\ll\frac{x}{(\log x)^\alpha},\qquad
 A_g(x)\ll\frac{x}{(\log x)^\beta}
\end{equation}
if and only if \(\alpha+\beta\le1\). When \(\alpha+\beta=1\),
neither bound can be replaced by little \(o\) while retaining the other.
\end{theorem}

Thus the largest common exponent is \(1/2\). How small can the two
constants be? We fix the first nonzero index
\(a=\min\supp g=\min\supp f\), where the equality follows from \eqref{pair}.
Otherwise both constants could be made arbitrarily small. Starting with
a pair nonzero at \(1\), moving each value at \(n\) to \(an\) and filling
the gaps with zeros preserves \eqref{pair} and divides both leading constants by \(a\).

\begin{theorem}\label{sharp}
Fix an integer \(a\ge1\) and positive \(\alpha,\beta\) with \(\alpha+\beta=1\).
For \(U,V>0\), a M\"obius pair with first nonzero index \(a\) can satisfy
\[
 A_f(x)\le U\frac{x}{(\log x)^\alpha},\qquad
 A_g(x)\le V\frac{x}{(\log x)^\beta}
\]
for all sufficiently large \(x\) if and only if
\begin{equation}\label{constant}
 UV>K_a(\alpha):=\frac{6\sin(\pi\alpha)}{\pi^3a^2}.
\end{equation}
\end{theorem}

For instance, if \(g(1)=1\), the infimum of the common constant for
\(\alpha=\beta=1/2\) is \(\sqrt{6/\pi^3}=0.43989681358\ldots\).
Thus \(0.4399\) works and \(0.4398\) does not. Even if we allow a
factor \(1+o(1)\) in both bounds, the inequality must be strict.

\subsection{A finite bound}

When both reciprocal sums diverge, we can still compare their rates of growth. Put
\[
 H_u(x)=\sum_{\substack{n\le x\\u(n)\ne0}}\frac1n.
\]
For example, \(A_u(x)\ll x/\sqrt{\log x}\) gives
\(H_u(x)\ll\sqrt{\log x}\) by partial summation. To rule out an
improvement we need a lower bound of order \(\log x\) for the product.

\begin{theorem}\label{finite}
Let \(a\) be the first nonzero index of a nonzero M\"obius pair.
For every real \(X\ge1\),
\begin{equation}\label{finitebound}
 a^2 H_f(aX)H_g(aX)\ \ge\ \sum_{n\le X}\frac{\mu^2(n)}{n}.
\end{equation}
Equality holds for every \(X\) if and only if \(f\) is supported on \(\{a\}\).
\end{theorem}

To see why the bound is sharp, suppose \(f\) vanishes except at \(a\).
By \eqref{pair}, \(g(an)=f(a)\mu(n)\) and \(g\) vanishes off the
multiples of \(a\). This explains both the squarefree integers on the
right of \eqref{finitebound} and the factor \(a^2\) on the left.

Start with \(a=1\). If \(n\) is squarefree, choosing a divisor of \(n\)
amounts to choosing a subset of its primes. Each prime \(p\) included
in that subset contributes a factor \(1/p\) to its weight. This turns
\eqref{finitebound} into a question about subset sums on a finite family.
The cutoff \(n\le X\) omits many products of the available primes.
Every subset of an allowed set, however, is still allowed. This is all
the induction needs.

Section~\ref{sets} proves the resulting finite inequality and describes
all cases of equality. Section~\ref{arithmetic} gives an elementary proof
of Theorem~\ref{threshold}. For the leading constants we replace \(1/p\)
by \(1/p^s\). Section~\ref{leading} explains why a single nonsquarefree
index then forces the strict inequality in Theorem~\ref{sharp}, and uses
the prime number theorem to construct examples approaching equality.
Sections~\ref{kernels} and~\ref{optimal} extend the finite inequality to
Dirichlet convolution and answer Sanna's question about the best density
constant \cite[pp.~7--8]{S}.

\section{Cancellation in subset sums}\label{sets}

Let \(\D\) be a finite nonempty family of finite sets closed under taking
subsets. Give each element \(i\) of its ground set \(E=\bigcup\D\) a
weight \(w_i>0\). For any function \(u\) on \(\D\) put
\[
 w(S)=\prod_{i\in S} w_i,\qquad
 W(\D)=\sum_{S\in\D}w(S),\qquad
 M_{\D}(u)=\sum_{\substack{S\in\D\\u(S)\ne0}}w(S),
\]
with \(w(\varnothing)=1\).

\begin{lemma}\label{boolean}
Let \(c\) take values in an abelian group, with \(c(\varnothing)\ne0\).
If \(F(S)=\sum_{T\subseteq S}c(T)\), then
\begin{equation}\label{mass}
 M_{\D}(c) M_{\D}(F)\ \ge\ W(\D).
\end{equation}
\end{lemma}

On the full power set with unit weights this gives
\(\#\supp(c)\,\#\supp(F)\ge2^{|E|}\).
In the special case of coefficients modulo two and a subset-closed input
support, this follows also from Cao and L\"u \cite[Theorem~1.2]{CL}.
They find a supported \(T\) with \(\#\supp(F)\ge2^{|E|-|T|}\), and all
\(2^{|T|}\) subsets of \(T\) lie in the input support.
Here the closure assumption concerns the domain. Either support may
have holes. For the question of infinitude of supports on general
partially ordered sets, see Goh \cite{G} and Sahay \cite{Sa}.

\subsection{Why count pairs together?}

One might try to split each \(S\in\D\) into disjoint parts \(T,U\)
with \(c(T)\ne0\) and \(F(U)\ne0\). Each such pair would contribute
exactly \(w(S)\) on the left of \eqref{mass}. This works modulo two.
In that case
\[
 \sum_{T\subseteq S}c(T)F(S\setminus T)
 =\sum_{\substack{T,U\subseteq S\\T\cap U=\varnothing}}c(T)c(U)=1,
\]
since interchanging \(T\) and \(U\) cancels every term except
\(c(\varnothing)^2\).

Over the integers even a five-element set can fail to split.
On the subsets of \(S=\{1,2,3,4,5\}\) take
\[
 c(\varnothing)=-2,\qquad c(\{i\})=1\quad(1\le i\le4),\qquad
 c(\{1,2,5\})=c(\{3,4,5\})=-1
\]
and set all other coefficients to zero. For each supported \(T\),
the sum \(F(S\setminus T)\) is zero. According as \(T\) is empty,
a singleton or a triple, the sum is \(-2+4-2\), \(-2+3-1\) or
\(-2+2\). We will instead separate pairs according to how often
they use a single distinguished element.

\subsection{Proof of Lemma~\ref{boolean}}

Induct on \(|E|\), with equality for \(E=\varnothing\).
Choose \(i\in E\) of weight \(w\). Let \(\D_0\) consist of the sets omitting
\(i\), and put \(\D_1=\{S:S\cup\{i\}\in\D,\ i\notin S\}\).
Then \(\D_1\subseteq\D_0\). For \(S\) in the respective families write
\(c_0(S)=c(S)\) and \(c_1(S)=c(S\cup\{i\})\), and likewise for \(F\).
Writing \(Z\) for summation over subsets, we have
\[
 F_0=Zc_0,\qquad F_1=Z(c_0+c_1),\qquad F_1-F_0=Zc_1 .
\]
The last two identities hold on \(\D_1\), where restrictions from
\(\D_0\) are understood.

Let \(a_j=M_{\D_j}(c_j)\), \(b_j=M_{\D_j}(F_j)\) and
\(W_j=W(\D_j)\) for \(j=0,1\). These masses omit the weight of \(i\).
The product in \eqref{mass} is
\begin{equation}\label{split}
 a_0 b_0+w(a_1 b_0+a_0 b_1)+w^2 a_1 b_1 .
\end{equation}
Pairs omitting \(i\) already give \(a_0 b_0\ge W_0\) by induction.
Since \(W(\D)=W_0+wW_1\), it suffices to pay for the sets containing
\(i\) with pairs using \(i\) exactly once. We claim that
\begin{equation}\label{cross}
 a_1 b_0+a_0 b_1\ge W_1 .
\end{equation}

If \(a_1\ge a_0\) or \(b_1\ge b_0\), one summand already suffices,
since \(a_0 b_0\ge W_0\ge W_1\).
Suppose then that \(a_1<a_0\) and \(b_1<b_0\).
At least one of \(c_1\) and \(c_0+c_1\) is nonzero at the empty set,
since \((c_0+c_1)(\varnothing)-c_1(\varnothing)=c(\varnothing)\).
Apply induction to whichever has this property. A sum or difference
can be nonzero only on the union of the two supports, so we get
\[
 \begin{aligned}
 W_1&\le a_1(b_0+b_1)\le a_1 b_0+a_0 b_1
      &&\text{if } c_1(\varnothing)\ne0,\\
 W_1&\le (a_0+a_1)b_1\le a_1 b_0+a_0 b_1
      &&\text{if } (c_0+c_1)(\varnothing)\ne0.
 \end{aligned}
\]
This proves \eqref{cross} and completes the induction.\hfill\(\square\)

\subsection{Equality}\label{eqsets}

Equality in \eqref{mass} forces \(a_1 b_1=0\) in \eqref{split}
for \emph{every} choice of \(i\). Thus no element occurs on both
sides, and each occurs on at least one since
\(F(\{i\})=c(\varnothing)+c(\{i\})\).
Partition \(E=P\sqcup Q\) according as the element occurs in the
support of \(c\) or of \(F\). Write \(\D_P=\{S\in\D:S\subseteq P\}\)
and similarly for \(Q\).

On \(\D_P\) only the empty set can support \(F\), so inversion gives
\(c(S)=(-1)^{|S|}c(\varnothing)\). On \(\D_Q\) only the empty set can
support \(c\), so \(F(S)=c(\varnothing)\).
The left side of \eqref{mass} therefore counts all unions of a set in
\(\D_P\) and a set in \(\D_Q\), each with its own weight. Every member
of \(\D\) occurs once. Equality requires all these unions to belong
to \(\D\), since the weights are positive.

Conversely, given such a partition with all unions allowed, take
\(c(S)=(-1)^{|S|}c(\varnothing)\) on \(\D_P\) and zero elsewhere.
Summing over subsets gives \(F(S)=c(\varnothing)\) on \(\D_Q\) and
zero elsewhere. This gives equality for every choice of weights.

\section{The sharp exponents}\label{arithmetic}

\subsection{Starting at the first nonzero value}\label{grouping}

If \(g(1)\ne0\), apply Lemma~\ref{boolean} to the prime sets of the
squarefree integers up to \(X\), with \(w_p=1/p\).
The two masses are the parts of \(H_g(X)\) and \(H_f(X)\) coming from
squarefree integers. This proves \eqref{finitebound} when \(a=1\).

For general \(a\) we want to start the same argument with \(f(a)\).
Simply replacing \(g(n)\) by \(g(an)\) can lose divisors. For instance,
when \(a=2\), we have \(f(6)=g(2)+g(3)+g(6)\), and the rescaled
input misses \(g(3)\). The two terms \(g(3)\) and \(g(6)\) enter
\(f(2n)\) under exactly the same condition, namely \(3\mid n\).
We can group them together.

For each \(v\), the least \(b\) such that \(v\mid ab\) is
\(b=v/\gcd(v,a)\), so \(v\mid an\) exactly when \(b\mid n\).
Put
\[
 c(b)=\sum_{v\,:\,v/\gcd(v,a)=b}g(v).
\]
Each group is finite since \(v\mid ab\). We have \(c(1)=f(a)\ne0\) and
\(\sum_{b\mid n}c(b)=f(an)\).
If \(b\le X\) and \(c(b)\ne0\), choose one contributing \(v\)
with \(g(v)\ne0\). Different \(b\)'s give different \(v\)'s, and
\(1/b\le a/v\). Hence \(H_c(X)\le aH_g(aX)\). Also
\(H_{f(a\,\cdot)}(X)\le aH_f(aX)\). Applying the case already proved
to \(c\) and its divisor sum proves \eqref{finitebound}.

Suppose equality holds for every \(X\). Every comparison of masses
must be exact. Each supported \(v\) must be chosen once \(X\ge v\),
with \(1/b=a/v\), so \(v=ab\). Thus \(g\) is supported on multiples
of \(a\) and \(c(b)=g(ab)\). Both \(c(n)\) and \(f(an)\) vanish
on nonsquarefree \(n\), since those terms were discarded. Hence for
every prime \(p\),
\[
 0=f(ap^2)=f(ap)+c(p^2)=f(ap).
\]
It follows that \(c(p)=-c(1)\ne0\) for every prime. In the equality
description of Section~\ref{eqsets}, every prime therefore lies on the
\(c\) side. This leaves only \(f(a)\), since \(f\) also vanishes off
the multiples of \(a\).\hfill\(\square\)

\subsection{The obstruction}

The squarefree integers in Theorem~\ref{finite} contribute
\begin{equation}\label{squarefree}
 \sum_{n\le X}\frac{\mu^2(n)}n
 =\sum_{d\le\sqrt X}\frac{\mu(d)}{d^2}\sum_{m\le X/d^2}\frac1m
 =\frac{6}{\pi^2}\log X+O(1).
\end{equation}
Here we used \(\mu^2(n)=\sum_{d^2\mid n}\mu(d)\), the convergence of
\(\sum_{d\ge1}(\log d)/d^2\) and \(\sum_{d\ge1}\mu(d)/d^2=1/\zeta(2)\).
For \(0<\gamma<1\), partial summation gives
\begin{equation}\label{parts}
 A_u(x)\ll\frac{x}{(\log x)^\gamma}
 \quad\Longrightarrow\quad
 H_u(x)=\frac{A_u(x)}x+\int_1^x\frac{A_u(t)}{t^2}\,\dd t
 \ll(\log x)^{1-\gamma}.
\end{equation}
The implication also holds with little \(o\) on both sides, by
starting the integral at a sufficiently large fixed point.

For \(\alpha,\beta\in(0,1)\) the bounds \eqref{counts} thus give
\(H_f(aX)H_g(aX)\ll(\log X)^{2-\alpha-\beta}\) for a fixed pair.
This contradicts \eqref{finitebound} and \eqref{squarefree} if
\(\alpha+\beta>1\), or if \(\alpha+\beta=1\) and either bound is little
\(o\). If either exponent is at least one, decrease the exponents into
\((0,1)\) while keeping their sum above one. This proves the necessary
conditions in Theorem~\ref{threshold}.

\subsection{Sharing the primes}\label{sharing}

For the converse we adapt the construction of Pollack and Sanna
\cite[\S\S5--6]{PS}. They split the primes other than \(3\) by
their residues modulo \(3\) to get equal savings. To prescribe unequal
savings, split the primes according to their positions in increasing order.

It suffices to attain \(\alpha+\beta=1\), since weakening a bound
then gives every smaller pair of exponents. Put the \(j\)-th prime
\(p_j\) in \(P\) if
\(\lfloor j\alpha\rfloor-\lfloor(j-1)\alpha\rfloor=1\), and in \(Q\)
otherwise. For \(\alpha=1/2\) this just alternates the primes.
Exactly \(\lfloor m\alpha\rfloor\) of the first \(m\) primes belong to
\(P\). Summing by parts against the decreasing weights \(1/p_j\) gives
\[
 \sum_{\substack{p\le x\\p\in P}}\frac1p
 =\alpha\sum_{p\le x}\frac1p+O(1).
\]
The analogous formula holds for \(Q\) with \(\beta\).

Let \(D(P)\) consist of \(1\) and the products of primes in \(P\),
allowing repetition. Define
\[
 g(n)=\mu(n)\ind_{D(P)}(n),\qquad f(n)=\ind_{D(Q)}(n).
\]
Summing \(g\) over the divisors of \(n\) gives a factor \(1-1\)
for each prime of \(P\) dividing \(n\), so \eqref{pair} holds.
To count the supports, first observe that
\begin{equation}\label{primesplit}
 \sum_{\substack{m\le x\\m\in D(P)}}\frac1m
 \le \prod_{\substack{p\le x\\p\in P}}(1-1/p)^{-1}
 \ll(\log x)^\alpha .
\end{equation}
Indeed \(\sum_{p\le x}1/p\le\log\log x+O(1)\).
For a quick proof, take \(s=1+1/\log x\). Then
\(\sum_{p\le x}p^{-s}\le\log\zeta(s)\le\log(1+\log x)\),
and replacing \(p^{-s}\) by \(1/p\) costs at most
\((\log x)^{-1}\sum_{p\le x}(\log p)/p=O(1)\) by Chebyshev's bound.

We recover a factor of \(\log x\) by counting each \(n\) with weight
\(\log n=\sum_{p^j\mid n,\,j\ge1}\log p\).
Removing \(p^j\) leaves an integer still in \(D(P)\), so
\[
 \sum_{\substack{n\le x\\n\in D(P)}}\log n
 \le\sum_{\substack{m\le x\\m\in D(P)}}\ \sum_{p^j\le x/m}\log p
 \ll x(\log x)^\alpha
\]
by \eqref{primesplit} and Chebyshev's bound
\(\sum_{p^j\le y}\log p\ll y\).
For completeness, the sum over \(m<p^j\le 2m\) is at most
\(\log\binom{2m}{m}\le 2m\log2\), by the prime valuations of the
binomial coefficient. Summing at powers of two proves the bound.
Separate out the integers up to \(\sqrt x\). Each larger term contributes
at least \(\frac12\log x\), so we obtain
\(A_g(x)\ll x/(\log x)^\beta\), and interchanging the prime classes
gives \(A_f(x)\ll x/(\log x)^\alpha\). This completes the proof of
Theorem~\ref{threshold}.\hfill\(\square\)

\section{The sharp leading constants}\label{leading}

Throughout this section \(\alpha,\beta>0\) and \(\alpha+\beta=1\).
Why does the sharp finite inequality leave room for improvement?
For \(a=1\) and equal exponents, an eventual common constant \(C\)
gives \(H_f(X),H_g(X)\le (2C+o(1))\sqrt{\log X}\) by \eqref{parts}.
Thus \eqref{finitebound} only forces \(4C^2\ge6/\pi^2\).
The product on the left counts pairs of indices up to \(X\) even when
their product far exceeds \(X\). We can avoid this mismatch by giving
a pair \((i,j)\) weight \((ij)^{-s}\) and summing without a cutoff.

\subsection{The lower bound}

For a pair starting at \(a\), suppose the two numbers
\[
 L_f=\limsup_{x\to\infty}\frac{A_f(x)(\log x)^\alpha}{x},\qquad
 L_g=\limsup_{x\to\infty}\frac{A_g(x)(\log x)^\beta}{x}
\]
are finite. We will prove \(L_fL_g>K_a(\alpha)\). The two upper
limits may be approached along different sequences.

Write \(D_u(s)=\sum_{u(n)\ne0}n^{-s}\) for real \(s>1\). For \(t\downarrow0\),
partial summation gives
\begin{equation}\label{gamma}
 \limsup_{t\downarrow0}t^\beta D_f(1+t)\le L_f\Gamma(\beta),\qquad
 \limsup_{t\downarrow0}t^\alpha D_g(1+t)\le L_g\Gamma(\alpha).
\end{equation}
Indeed, in \(D_f(1+t)=(1+t)\int_1^\infty A_f(x)x^{-2-t}\,\dd x\),
the contribution up to any fixed \(X>1\) is bounded. Beyond a sufficiently
large \(X\) use \(A_f(x)\le(L_f+\epsilon)x/(\log x)^\alpha\).
Putting \(v=t\log x\) gives
\[
 t^\beta\int_X^\infty\frac{x^{-1-t}}{(\log x)^\alpha}\,\dd x
 =\int_{t\log X}^\infty e^{-v}v^{\beta-1}\,\dd v\longrightarrow\Gamma(\beta).
\]
Let \(\epsilon\) decrease to zero and argue similarly for \(g\).

Use the grouping of Section~\ref{grouping}, so \(F(n)=f(an)=\sum_{b\mid n}c(b)\)
and \(c(1)\ne0\). Since the representative \(v\) of each supported \(b\)
satisfies \(v\le ab\), we have \(D_c(s)\le a^sD_g(s)\) and
\(D_F(s)\le a^sD_f(s)\). Denote the squarefree part of a series by a
superscript \({\rm sf}\). Lemma~\ref{boolean} with weights \(p^{-s}\)
on the squarefree integers through \(X\), followed by \(X\to\infty\), gives
\begin{equation}\label{sfproduct}
 a^{2s}D_g(s)D_f(s)\ge D_c(s)D_F(s)
 \ge D_c^{\rm sf}(s)D_F^{\rm sf}(s)
 \ge Z(s):=\prod_p(1+p^{-s})=\frac{\zeta(s)}{\zeta(2s)}.
\end{equation}
Putting \(s=1+t\) and multiplying by \(t\), we get
\[
 L_f L_g\ge\frac{1}{a^2\zeta(2)\Gamma(\alpha)\Gamma(\beta)}
 =K_a(\alpha)
\]
from \eqref{gamma}, \(tZ(1+t)\to1/\zeta(2)\) and Euler's reflection formula.

\subsection{Why equality is impossible}\label{strict}

At least one of \(c,F\) is nonzero at some nonsquarefree \(m\).
Otherwise \(F(n)=F(n^2)\), since \(n\) and \(n^2\) have the same squarefree
divisors. Then \(F(n)=0\) for \(n>1\), so \(c=F(1)\mu\). This would give
\(D_c(1+t)=Z(1+t)\), contradicting \(D_c(1+t)=O(t^{-\alpha})\) from
\eqref{gamma} since \(\alpha<1\).

The single term \(m^{-s}\) would disappear on multiplying by \(s-1\).
What matters is that we can start the subset inequality again at \(m\).
It gives a whole family of pairs omitted from the squarefree product
in \eqref{sfproduct}.

Let \(r\) range over the squarefree integers coprime to \(m\).
For \(d\mid m\) write \(c_d(r)=c(dr)\), \(F_d(r)=F(dr)\), and let
\(Tu(r)=\sum_{b\mid r}u(b)\). Factoring divisors of \(dr\) gives
\(F_d=T(\sum_{e\mid d}c_e)\). We can use this identity at \(d=m\)
or invert it in \(d\) to isolate \(c_m\). In each row below \(v=Tu\).
\[
 \begin{array}{c|cc}
 \text{condition}&u&v\\ \hline\noalign{\vskip 4pt}
 c(m)\ne0 & c_m & \displaystyle\sum_{d\mid m}\mu(m/d)F_d\\[5pt]
 F(m)\ne0 & \displaystyle\sum_{d\mid m}c_d & F_m
 \end{array}
\]
For example, when \(m=4\) the first row says \(Tc_4=F_4-F_2\).
For odd \(r\), subtracting \(F(2r)\) from \(F(4r)\) leaves precisely
the divisors \(4b\) with \(b\mid r\).

In either row \(u(1)=v(1)\ne0\). Applying Lemma~\ref{boolean} as before,
now excluding the primes dividing \(m\), gives
\[
 \left(\sum_{u(r)\ne0}r^{-s}\right)
 \left(\sum_{v(r)\ne0}r^{-s}\right)
 \ge Z_m(s):=\frac{Z(s)}{\prod_{p\mid m}(1+p^{-s})}.
\]

For each \(r\) supporting \(u\) choose one contributing \(dr\) supporting
\(c\), and do the same for \(v\) and \(F\). Each choice is injective
since \(\gcd(dr,m)=d\). It retains at least \(m^{-s}\) times the original
weight. In the first row the input index is always a multiple of \(m\),
and in the second row the output index is. Thus all the resulting pairs
are disjoint from the squarefree pairs already counted. We have proved
\begin{equation}\label{extra}
 D_c(s)D_F(s)\ge Z(s)+m^{-2s}Z_m(s).
\end{equation}
The same limit now yields
\[
 L_fL_g\ge K_a(\alpha)
 \left(1+\frac{1}{m^2\prod_{p\mid m}(1+1/p)}\right)>K_a(\alpha).
\]
The gap depends on the pair. We next show that it can be arbitrarily small.

\subsection{Counting the two supports}\label{counting}

Start with \(a=1\) and the prime partition of Section~\ref{sharing}.
Allow finitely many primes to change sides. Among the first \(j\) primes,
the number in \(P\) is still \(\alpha j+O(1)\).
The two support series are
\[
 D_g(s)=\prod_{p\in P}(1+p^{-s}),\qquad
 D_f(s)=\prod_{p\in Q}(1-p^{-s})^{-1}.
\]
In \(\log D_g(s)-\alpha\log\zeta(s)\) the linear terms
\(\sum_p(\ind_P(p)-\alpha)p^{-s}\) converge uniformly down to \(s=1\)
by summation by parts and the bounded discrepancy. All higher terms
converge absolutely and uniformly there. The same argument applies to
\(f\) with \(\beta\). Hence for some \(B_g,B_f>0\),
\begin{equation}\label{eulerconstants}
 D_g(1+t)\sim B_g t^{-\alpha},\qquad
 D_f(1+t)\sim B_f t^{-\beta},\qquad
 B_gB_f=\prod_{p\in P}(1-p^{-2}),
\end{equation}
where the last identity follows by dividing \(D_gD_f\) by \(\zeta\).

We need asymptotic counts to know how changing one prime affects the
two bounds. Let \(u\) be the indicator of either support and take
\((B,\rho)=(B_g,\alpha)\) or \((B_f,\beta)\) accordingly. First,
\begin{equation}\label{karamata}
 H_u(x)\sim\frac{B}{\Gamma(1+\rho)}(\log x)^\rho.
\end{equation}
This is the Hardy--Littlewood--Karamata theorem applied to the masses
\(u(n)/n\) at \(\log n\). Here is Karamata's polynomial approximation
argument \cite[pp.~29--31]{K} in this setting.

Put \(L=\log x\). Map \(n\) to \(y=n^{-1/L}\), so \(n\le x\) becomes
\(y\ge e^{-1}\). Place mass \(L^{-\rho}u(n)y/n\) at \(y\).
Then \eqref{eulerconstants} gives the limit of every moment,
\[
 L^{-\rho}D_u(1+(j+1)/L)\ \longrightarrow\
 \frac{B}{(j+1)^\rho}
 =\frac{B}{\Gamma(\rho)}\int_0^\infty (e^{-v})^j e^{-v}v^{\rho-1}\,\dd v
 \qquad(j\ge0).
\]
Since the total masses are bounded by the case \(j=0\), polynomial
approximation lets us replace \(y^j\) by any continuous function on
\([0,1]\), with \(y=e^{-v}\) on the right.

To cancel \(y\) on the retained terms, use Karamata's test function
\cite[p.~320]{K0}, equal to \(1/y\) on \([e^{-1},1]\) and zero below.
Continuous upper and lower bounds suffice since the limiting measure
has no atom at the jump. Thus
\(L^{-\rho}H_u(x)\to B\int_0^1 v^{\rho-1}\,\dd v/\Gamma(\rho)\),
proving \eqref{karamata}.

To pass from reciprocal sums to counts, weight each index by \(\log n\)
as in Section~\ref{sharing}. Write \(-D'_u/D_u=\sum_d\lambda(d)d^{-s}\).
For the support of \(g\), the only nonzero coefficients are
\(\lambda(p^j)=(-1)^{j-1}\log p\) for \(p\in P\), \(j\ge1\).
For \(f\) they are \(\lambda(p^j)=\log p\) for \(p\in Q\), \(j\ge1\).
The prime number theorem gives
\[
 \Psi(y):=\sum_{d\le y}\lambda(d)=\rho y+o(y).
\]
Indeed summation by parts against \(\log p\) gives a discrepancy of
\(O(\log y)\) from the fraction \(\rho\) of the full prime sum.
Higher powers contribute \(O(\sqrt y\log y)\) in absolute value.

Multiplying the series by \(D_u\) gives \(u(n)\log n=(u*\lambda)(n)\).
Consequently
\[
 \sum_{n\le x}u(n)\log n
 =\sum_{m\le x}u(m)\Psi(x/m)\sim \rho x H_u(x).
\]
For \(m\le x/T\) the relative error in replacing \(\Psi(x/m)\) by
\(\rho x/m\) is uniformly small for large \(T\). On \(m>x/T\) the
total error is \(O(x(1+\log T))=o(xH_u(x))\) for each fixed \(T\),
since \(0\le u\le1\). Finally, replacing \(\log n\) by \(\log x\)
costs at most \(\sum_{n\le x}\log(x/n)=O(x)\). Thus
\begin{equation}\label{asym}
 A_u(x)\sim\frac{B}{\Gamma(\rho)}\frac{x}{(\log x)^{1-\rho}}.
\end{equation}

\subsection{Fitting both constants}

Dilate the pair by \(a\) as in the introduction. By \eqref{asym} the
leading constants for \(f,g\) are now
\(F_0=B_f/(a\Gamma(\beta))\) and \(G_0=B_g/(a\Gamma(\alpha))\).
We use the small primes to control their product and larger primes
to adjust their relative sizes.

Put all primes through \(Y\) in \(P\). By \eqref{eulerconstants},
whatever finite changes we make above \(Y\),
\[
 F_0G_0\le W_Y:=\frac{\prod_{p\le Y}(1-p^{-2})}
 {a^2\Gamma(\alpha)\Gamma(\beta)}
 \longrightarrow K_a(\alpha).
\]
Given \(UV>K_a(\alpha)\), choose \(Y\) so large that
\((1+1/Y)W_Y<UV\). It suffices to place \(G_0\) in \((W_Y/U,V)\).
Moving \(p>Y\) from \(Q\) to \(P\) multiplies \(G_0\) by \(1+1/p\).
The reverse move divides it by that factor. Each step is too small
to cross the entire interval, and both classes have divergent sums of
prime reciprocals by Section~\ref{sharing}. Thus finitely many moves in
the required direction give \(G_0<V\) and \(F_0\le W_Y/G_0<U\).
Equation~\eqref{asym} gives the two eventual bounds, completing the
proof of Theorem~\ref{sharp}.\hfill\(\square\)

\section{Dirichlet convolution}\label{kernels}

How much of the proof depends on giving every divisor the same
coefficient? Let \(\nu\) be multiplicative, with \(\nu(1)=1\), and take
\[
 f(n)=(\nu*g)(n)=\sum_{v\mid n}\nu(n/v)g(v).
\]
No multiplicativity is assumed of \(g\). Put
\(\Sf=\{n:\mu^2(n)=1,\ \nu(n)\ne0\}\). These are the squarefree
integers using only primes at which \(\nu\) is nonzero.

\begin{theorem}\label{kernel}
If the first nonzero index of \(g\) is \(a\), then for every \(X\ge1\),
\begin{equation}\label{conv}
 a^2 H_f(aX)H_g(aX)\ \ge\
 \sum_{\substack{n\le X\\ n\in\Sf}}\frac1n .
\end{equation}
\end{theorem}

\begin{proof}
For \(a=1\) simply divide by \(\nu(n)\) on \(\Sf\).
Since \(n\) is squarefree, the result is the divisor sum of
\(g(v)/\nu(v)\). When \(a>1\), primes dividing \(a\) may also
divide \(n\). We show how to keep those primes in the bound.

Define \(c\) on \(\Sf\) by inversion from
\[
 F(n)=\frac{f(an)}{\nu(n)}=\sum_{b\mid n}c(b).
\]
Then \(c(1)=g(a)\ne0\). As before, \(F\) has mass at most
\(aH_f(aX)\). It remains to bound the mass of \(c\).
For each \(v\le aX\), write \(v/a=b_0/h\) in lowest terms.
The coefficient of \(g(v)\) in \(F(n)\) vanishes unless \(b_0\mid n\).
If \(b_0\notin\Sf\) it never contributes. Otherwise, writing
\(n=b_0m\in\Sf\), that coefficient is
\begin{equation}\label{coef}
 \frac{\nu(hm)}{\nu(b_0)\nu(m)} .
\end{equation}

For example, return to \(a=2\), \(v=3\) and take \(\nu\) to be the
ordinary divisor-counting function. Now \(g(3)\) has coefficient
\(2/2=1\) in \(F(3)\) and \(3/4\) in \(F(6)\). After inversion its
coefficients in \(c(3)\) and \(c(6)\) are \(1\) and \(-1/4\).
It has split across two indices, but their combined weight
\(1/3+1/6=1/2\) is still below the available \(a/v=2/3\).

In general every prime factor of \(m\) that does not divide \(h\) cancels from \eqref{coef}.
Thus, once \(b_0\) is present, the coefficient depends only on which
primes dividing \(h\) are present. In the inverse subset sum this
means that \(g(v)\) can occur in \(c(b)\) only for
\[
 b=b_0d,\qquad d\mid\prod_{p\mid h}p.
\]
Indeed, if \(b_0\nmid b\), none of the divisors of \(b\) contributes.
If a prime of \(b\) divides neither \(b_0\) nor \(h\), pairing divisors
with and without that prime cancels their contributions in the inversion.

A single \(g(v)\) can therefore contribute at several indices,
but their total weight is at most
\[
 \frac1{b_0}\prod_{p\mid h}\left(1+\frac1p\right)
 \le\frac{h}{b_0}=\frac av .
\]
Summing over \(v\le aX\) with \(g(v)\ne0\) bounds the mass of \(c\)
by \(aH_g(aX)\). Lemma~\ref{boolean} on \(\Sf\cap[1,X]\), with
integers identified with their prime sets, proves \eqref{conv}.
\end{proof}

\subsection{The dependence on the first index}

Suppose from now on that \(\supp(\nu)\) has positive natural density.
By Sanna \cite[Lemma~2.4]{S}, the sum of \(1/p\) over primes with
\(\nu(p)=0\) converges, and the density of \(\Sf\) is
\begin{equation}\label{delta}
 \De=\prod_p(1-1/p)\left(1+\frac{\ind_{\nu(p)\ne0}}p\right)
 =\frac6{\pi^2}\prod_{\nu(p)=0}(1+1/p)^{-1}>0.
\end{equation}
Consequently the right side of \eqref{conv} is asymptotic to
\(\De\log X\) by partial summation.

\begin{corollary}\label{density}
Theorem~\ref{threshold} holds unchanged with \(f=\nu*g\) in place of
\eqref{pair}. For nonzero \(g\) with \(H_g(\infty)<\infty\), the natural density
\(d(\supp(f))\) exists and
\begin{equation}\label{den}
 d(\supp(f)) H_g(\infty)\ \ge\ \frac{\De}{a^2}.
\end{equation}
\end{corollary}

\begin{proof}
The obstruction follows from \eqref{parts} and \eqref{conv}.
For the converse, split the primes into \(P,Q\) as before and put
\(\nu_P=\nu\ind_{D(P)}\), \(\nu_Q=\nu\ind_{D(Q)}\).
Unique factorization gives \(\nu=\nu_P*\nu_Q\).
Take \(g\) to be the Dirichlet inverse of \(\nu_P\), so \(f=\nu_Q\).
The inverse is multiplicative and vanishes on every positive power
of each prime in \(Q\), by the inverse recursion at that prime.
Hence the same two counting estimates apply.

When \(H_g(\infty)<\infty\), Sanna's density theorem
\cite[Theorem~1.2]{S} gives existence of \(d(\supp(f))\).
Now divide \eqref{conv} by \(\log X\) and use
\(H_f(aX)/\log X\to d(\supp(f))\).
\end{proof}

Sanna \cite[Theorem~1.3]{S} obtained the lower bound \(\De\)
for multiplicative \(g\), for which \(a=1\). His Remark~4.1 explains
why the same positive constant cannot hold for unrestricted \(g\).
The factor \(a^{-2}\) in \eqref{den} is sharp. For \(\nu=\mu\)
and \(g=\ind_{\{a\}}\), the output is supported on \(a\) times the
squarefree integers, so the product is exactly \(6/(\pi^2a^2)\).

\section{The best density constant for multiplicative inputs}\label{optimal}

Following Remark~4.1, Sanna \cite[pp.~7--8]{S} asked for the value of
\[
 C_\nu=\inf_g\,d(\supp(\nu*g))\,H_g(\infty),
\]
where \(g\) is multiplicative with \(g(1)=1\) and \(H_g(\infty)<\infty\).
He showed that \(\De\le C_\nu\le d(\supp(\nu))\), with equality
throughout for \(\nu=\mu\). We give a finite calculation of
\(C_\nu/\De\) to arbitrary relative accuracy, then evaluate \(C_\nu\)
for every iterated divisor sum.

\subsection{A formula using only prime powers}

For multiplicative inputs the two factors in the infimum have Euler
products. We first minimize the contribution of one prime, then show
that finitely many of these choices suffice to approach the infimum.
At a prime \(p\) put \(r=1/p\) and write
\begin{equation}\label{local}
 x_0=1,\qquad y_j=\sum_{i=0}^j\nu(p^{j-i})x_i,\qquad
 L_p=1+r\ind_{\nu(p)\ne0}.
\end{equation}
Here \(x_i=g(p^i)\) and \(y_j=(\nu*g)(p^j)\).
For \(h\ge1\) define
\begin{equation}\label{minimum}
 B_p(h)=\min_{x_1,\ldots,x_h\in\mathbb C}
 \frac1{L_p}
 \left(\sum_{\substack{0\le i\le h\\x_i\ne0}}r^i\right)
 \left(\sum_{\substack{0\le j\le h\\y_j\ne0}}r^j\right).
\end{equation}
The normalization removes exactly the contribution already forced by
indices \(0\) and \(1\). Both constant terms are \(1\),
and if \(\nu(p)\ne0\) then \(y_1-x_1=\nu(p)\) forces a linear term.
Thus \(B_p(h)\ge1\).

The minimum involves only finitely many support choices. For each
pair of allowed supports, set all entries outside them to zero and
test the linear equations \eqref{local} for consistency. This assumes
exact arithmetic and zero tests for the supplied kernel values. Take the
smallest cost of a feasible pair. Any extra zeros only decrease the
cost, and the actual supports of a minimizer are among the choices.

\begin{theorem}\label{best}
For every integer \(T\ge2\) set
\[
 B(T)=\prod_{p\le T} B_p\left(\left\lfloor\frac{2\log T}{\log p}\right\rfloor\right).
\]
Then
\begin{equation}\label{bestestimate}
 B(T)\ \le\ C_\nu/\De\ \le\ e^{4/T} B(T).
\end{equation}
In particular \(C_\nu=\De\lim_{T\to\infty}B(T)\) and
\(C_\nu=C_{\nu^{-1}}\), where \(\nu^{-1}\) is the Dirichlet inverse.
\end{theorem}

\begin{proof}
Write \(R_p(x)\) for the expression in \eqref{minimum} using all
indices \(i,j\ge0\) for a given sequence \(x\).
For any admissible \(g\), the Euler product for its reciprocal sum
and Sanna's density formula \cite[Lemma~2.4]{S} for the output give
\begin{equation}\label{euler}
 \frac{d(\supp(\nu*g))H_g(\infty)}{\De}
 =\prod_p R_p(x).
\end{equation}
Each factor is at least one and truncating its sums can only decrease
it. This proves the lower bound.

An independent choice at every prime might give a divergent reciprocal
sum for \(g\). Instead, at \(p\le T\) take a minimizing vector through
\(h=\lfloor 2\log T/\log p\rfloor\) and put \(x_i=0\) for \(i>h\).
At \(p>T\) take \(x_i=0\) for all \(i\ge1\). The resulting multiplicative
\(g\) has finite support.

For \(p\le T\) only the output sum has a tail. It is at most
\(r^{h+1}/(1-r)\le2/T^2\), whereas the truncated sum is at least \(1\).
For \(p>T\) the local output is \(\nu(p^j)\) at index \(j\), so
\(R_p(x)\le1+2/p^2\).
The ratio of the product in \eqref{euler} to \(B(T)\) is at most
\[
 \exp\left(\sum_{p\le T}\frac2{T^2}+\sum_{p>T}\frac2{p^2}\right)
 \le e^{4/T}.
\]
Finally, \(\nu^{-1}(p)=-\nu(p)\), so the inverse also has positive
support density by \cite[Lemma~2.4]{S}, with the same \(\De\) and \(L_p\).
In every truncation, inversion exchanges the two vectors in \eqref{local},
leaving \(B_p(h)\) unchanged. This proves \(C_\nu=C_{\nu^{-1}}\).
Exchanging the functions globally need not preserve the requirement
that the input have finite reciprocal sum.
\end{proof}

\subsection{Iterated divisor sums}

Let \(d_k(n)\) count ordered \(k\)-tuples of positive integers with
product \(n\). Convolution by \(d_k\) takes the divisor sum \(k\) times.
The bound \(\De=6/\pi^2\) is the same for all \(k\), since \(d_k(p)=k\).
The best constant detects the number of iterations.

\begin{theorem}\label{divisor}
For each integer \(k\ge1\),
\[
 C_{d_k}=C_{d_k^{-1}}=\frac{1}{\zeta(k+1)}.
\]
For \(d_k\) the infimum is never attained. For \(d_k^{-1}\) the unique
minimizer is \(g=\ind_{\{1\}}\).
\end{theorem}

\begin{proof}
At each prime the two power series with coefficients \(x_i,y_j\) in
\eqref{local} satisfy
\[
 \sum_{j\ge0}y_jz^j=(1-z)^{-k}\sum_{i\ge0}x_i z^i
\]
for \(\nu=d_k\). Inverting the kernel exchanges the series, so the
local optimization is the same. Taking the two series to be
\((1-z)^k\) and \(1\) gives product of support sums
\(1+r+\cdots+r^k\). We show this is the minimum.

For \(k=2\) we have \(y_1=2+x_1\) and \(y_2=3+2x_1+x_2\).
Cancelling \(y_1\) requires \(x_1=-2\), and cancelling both terms
requires \(x_2=1\) as well. Each zero therefore requires a separate
nonzero input by the time that zero occurs. In general,
for every \(m\le k\) we claim
\begin{equation}\label{prefix}
 \#\{1\le j\le m:y_j=0\}\ \le\ \#\{1\le i\le m:x_i\ne0\}.
\end{equation}

To see this, restrict the coefficient vectors to indices \(0,\ldots,k\).
The matrix taking \(x\) to \(y\) is \(U^k\), where
\(U_{ji}=\ind_{i\le j}\) takes partial sums. Every minor of \(U\)
is zero or one. Indeed the selected rows are initial strings of ones
followed by zeros, and a nonzero determinant requires the respective
string lengths to be \(1,2,\ldots\) up to the size of the minor.
By Cauchy--Binet all minors of \(U^k\) are nonnegative. Moreover,
\begin{equation}\label{minor}
 \det (U^k)_{J,I}>0
 \quad\text{if } I=(i_1<\cdots<i_s),\quad J=(j_1<\cdots<j_s),
 \quad i_\ell\le j_\ell\ \text{for all }\ell .
\end{equation}
Indeed, start at \(I\) and move its largest index to its target,
then the next largest, and so on. Use the old list for the columns of \(U\) and the new list for
the rows. Each moved index stays below the next old index if there
is one, so the resulting minor is one. There are at most \(k\) strict moves, as only indices
below \(k\) can move. Fill the remaining steps with identity moves.
This supplies a positive term in Cauchy--Binet.

If \eqref{prefix} first fails at \(m\), let \(J\) list the zero output
indices from \(1\) to \(m\), and \(I\) the nonzero input indices from
\(0\) to \(m\), including \(0\). The two lists have the same length.
Before the \(\ell\)-th zero, at least \(\ell-1\) positive input indices
are supported, so \(i_\ell<j_\ell\). The submatrix in \eqref{minor}
annihilates the selected input vector, contradicting \(x_0=1\).

By \eqref{prefix} the two supports together have at least \(m\) entries
at positive indices through every \(m\le k\), counting overlaps twice.
The \(\ell\)-th such entry therefore contributes at least \(r^\ell\)
for \(\ell\le k\). The product of the two sums includes both lists
of positive-index terms, as each sum has constant term one.
This proves the asserted minimum for every truncation \(h\ge k\).
The same proof through \(h<k\) gives \(1+r+\cdots+r^h\).
Thus for fixed \(p\) the normalized minimum eventually equals
\((1+r+\cdots+r^k)/(1+r)\). Multiplying by \(\De\) as in
Theorem~\ref{best} gives, for either kernel,
\[
 C_\nu=\prod_p (1-1/p)(1+1/p+\cdots+1/p^k)
       =\prod_p(1-p^{-k-1})=\frac1{\zeta(k+1)}.
\]
Here the normalized factors lie between \(1\) and \(1+2/p^2\),
so the limit passes through the product.

What would it take to attain this value? For \(\nu=d_k\), if both
series have a nonzero term of positive degree, multiplying their support
sums gives a positive cross term in addition to the entire lower bound
from \eqref{prefix}. If the input series is \(1\), the output
\((1-z)^{-k}\) has nonzero coefficients beyond degree \(k\). Thus
equality for the full series forces the output to be \(1\) and the
input to be \((1-z)^k\).

Since the product of the local lower bounds in \eqref{euler} is positive,
global equality requires equality at every prime. For \(d_k\) this would
force \(g(p)=-k\) for every prime, contradicting \(H_g(\infty)<\infty\).
For the inverse kernel the two series exchange roles. The input series
must be the constant \(1\) at every prime, so \(g=\ind_{\{1\}}\).
This input is admissible and its output is supported on exactly the
integers divisible by no \((k+1)\)-st power of a prime.
\end{proof}

\subsection{When the kernel and its inverse are nowhere zero}

One might expect the best constant to be the smaller of the support
densities of \(\nu\) and \(\nu^{-1}\), since a single nonzero term in one of the two local series
leaves the entire kernel or its inverse on the other side.
Even when both densities are one, splitting the cancellation can do better.

\begin{corollary}\label{full}
If \(\nu\) and its Dirichlet inverse are both nowhere zero, then
\(C_\nu\ge 1/\zeta(4)\). Equality is possible.
\end{corollary}

\begin{proof}
At each prime we need only the first four coefficients in \eqref{local}.
If \(x_1,y_1\ne0\), the product of the two support sums is at least
\((1+r)^2\ge(1+r)(1+r^2)\). Otherwise we can assume \(x_1=0\),
by exchanging input and output and inverting the kernel if necessary.
Then \(y_1=\nu(p)\ne0\). If \(x_2\ne0\) we again have
\((1+r)(1+r^2)\). If \(x_2=0\), then \(y_2=\nu(p^2)\ne0\) and
\(y_3-x_3=\nu(p^3)\ne0\), giving at least \(1+r+r^2+r^3\).
Multiplying by \(1-r\) at each prime and taking the product proves
the bound.

For equality define the multiplicative kernel at every prime by
\[
 \sum_{j\ge0}\nu(p^j)z^j=\frac{1+z}{1+z^2}.
\]
This series and its reciprocal have no zero coefficients. Take \(g\)
to be the indicator of the squares of squarefree integers. Its local
series \(1+z^2\) gives output \(1+z\), so \(\nu*g\) is the squarefree
indicator. The reciprocal sum of the input is finite and the local
product attains \((1+r)(1+r^2)\) at every prime.
\end{proof}

\section*{Verification}\label{checks}

The proofs are independent of computation. From the root of the
accompanying verification archive, run \texttt{python3 checks/check.py}.
It tests Lemma~\ref{boolean} and the equality criterion on small
families, checks the five-element example, and verifies the divisor
grouping and the support bound for the coefficients in \eqref{coef}.
It checks the two identities used in Section~\ref{strict} and bounds
the common constant in Theorem~\ref{sharp} by rational arithmetic.
It also checks the local minima in Theorem~\ref{divisor} and the example
in Corollary~\ref{full} by solving finite systems of linear equations
over the rationals.

An independent AI audit checked the mathematics and exposition of the
nine-page draft of 26 December 2026 and reproduced its finite checks.
Theorem~\ref{sharp} and the attainment claims in Theorem~\ref{divisor}
arose during that review and are new to this version.


\begin{thebibliography}{9}
\small\setlength{\itemsep}{3pt}

\bibitem{CL}
X.~Cao and Z.~L\"u,
\href{https://doi.org/10.1007/s10801-011-0296-2}{M\"obius transform,
moment-angle complexes and Halperin--Carlsson conjecture},
\emph{J. Algebraic Combin.} \textbf{35} (2012), 121--140.
Numbering follows \href{https://arxiv.org/abs/0908.3174v2}{arXiv:0908.3174v2}.

\bibitem{G}
M.~K. Goh,
\href{https://doi.org/10.55016/6ej3y980}{An uncertainty principle for
M\"obius inversion on posets},
\emph{Contrib. Discrete Math.} \textbf{21} (2026), 142--148.

\bibitem{K0}
J.~Karamata,
\href{https://doi.org/10.1007/BF01194636}{\"Uber die Hardy-Littlewoodschen
Umkehrungen des Abelschen Stetigkeitssatzes},
\emph{Math. Z.} \textbf{32} (1930), 319--320.

\bibitem{K}
J.~Karamata,
\href{https://doi.org/10.1515/crll.1931.164.27}{Neuer Beweis und
Verallgemeinerung der Tauberschen S\"atze, welche die Laplacesche
und Stieltjessche Transformation betreffen},
\emph{J. Reine Angew. Math.} \textbf{164} (1931), 27--39.

\bibitem{P}
P.~Pollack,
\href{https://doi.org/10.4171/EM/178}{The M\"obius transform and the
infinitude of primes},
\emph{Elem. Math.} \textbf{66} (2011), 118--120.

\bibitem{PS}
P.~Pollack and C.~Sanna,
\href{https://doi.org/10.1017/S0004972712001128}{Uncertainty principles
connected with the M\"obius inversion formula},
\emph{Bull. Aust. Math. Soc.} \textbf{88} (2013), 460--472.

\bibitem{Sa}
A.~Sahay,
\href{https://arxiv.org/abs/2603.01018v2}{A note on the M\"obius
uncertainty principle for posets}, arXiv:2603.01018v2 (2026).

\bibitem{S}
C.~Sanna,
\href{https://doi.org/10.1016/j.jnt.2013.07.012}{On the asymptotic density
of the support of a Dirichlet convolution},
\emph{J. Number Theory} \textbf{134} (2014), 1--12.
Numbering follows \href{https://arxiv.org/abs/1303.5617v1}{arXiv:1303.5617v1}.
\end{thebibliography}
\end{document}